\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,geometry,fancyhdr,xcolor}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{174965}
\usepackage[capitalise,noabbrev]{cleveref}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{exam}[thm]{Example}

\crefname{thm}{Theorem}{Theorems}
\crefname{prop}{Proposition}{Propositions}
\crefname{lem}{Lemma}{Lemmas}
\crefname{cor}{Corollary}{Corollaries}
\crefname{exam}{Example}{Examples}
\crefname{rem}{Remark}{Remarks}
\crefname{defn}{Definition}{Definitions}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\GL}{\mathrm{GL}}\newcommand{\SL}{\mathrm{SL}}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Pic}{Pic}
\newcommand{\Rf}{R^{(5)}}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\titleblock}[3]{\hypersetup{pdftitle={#1},pdfkeywords={Habiro ring, integral descent, Mahler systems, cyclotomic norms}}\thispagestyle{plain}
\begin{center}\vspace*{2mm}{\Large\bfseries #2\par}\vspace{4mm}\end{center}
\begin{abstract}\noindent #3\end{abstract}}

\newcommand{\shorttitle}{Integral descent and periodic returns over the Habiro ring}
\newcommand{\bh}{\widehat B}

\newcommand{\Nm}{\mathcal N}

\newcommand{\trans}{^{\mathsf t}}
\begin{document}
\titleblock{Integral descent and periodic returns over the Habiro ring}
{Integral descent and periodic returns\\[2pt] over the Habiro ring}
{We give a criterion for a matrix with power substitution $q\mapsto q^p$ over the Habiro ring with completed coefficients to admit a finite projective model over the integral ring. If its inverse has pole order at most $c$ along $\Phi_p$, the criterion uses one test modulo $(q^p-1)^{c+1}$ and comparison with a rational norm at each nontrivial periodic order, with integral conjugators at almost all coefficient primes for that order. The exponent is sharp. For normalized sign twists of global rank-two matrices, periodic traces detect descent, yet continuum many distinct descending objects can have the same periodic spectra. With determinant $\Phi_p$ and simple diagonal periodic spectra, failure of descent after the singular test first occurs in rank two, or in rank eight for scalar twists of a global matrix of the same determinant, as $p$ and the coefficient ring vary. We also split off free summands of the underlying projective module. For $p=5$ with $2$ inverted and $31$ retained we give two global matrices with the same iterated images and all odd-order jets. For each other retained prime $t$, only the first admits a commuting arrow invertible off $\Phi_t$.}

\smallskip
{\small\noindent\emph{2020 Mathematics Subject Classification.} Primary 13J10. Secondary 13C10, 11R18.\\
\emph{Keywords.} Habiro ring, integral descent, Mahler systems, cyclotomic norms.\par}

\section{Introduction}

When a power substitution acts on roots of unity, some roots are periodic and the others eventually reach a periodic orbit. An integral matrix transported by this substitution defines an ordinary endomorphism after one turn around each periodic orbit. These endomorphisms are natural invariants of the matrix up to a change of basis. Two questions arise. Do the invariants detect whether the matrix is defined over a smaller coefficient ring? Do they determine its isomorphism class?

We study these questions over a cyclotomic completion, where an integral structure connects points of distinct orders. Our main result reduces existence of an integral form to separate tests at periodic orders and one finite-order comparison at the singular orbit. The tests at different periodic orders can be solved independently. The ability to vary the projective lattice of the form is essential to the proof.

\subsection{Rings and objects}
Fix a finite set $S$ of rational primes and a prime $p\notin S$. Write
\[
 B=\Z[S^{-1}],\qquad \bh=\prod_{\ell\notin S}\Z_\ell,\qquad
 P_n=\prod_{j=1}^n(q^j-1),\qquad d=\Phi_p(q).
\]
We call a prime outside $S$ a retained prime. Put
\[
 H_n=B[q^{\pm1}]/P_n,\quad H=\varprojlim H_n,\quad
 R_n=H_n\otimes_B\bh,\quad R=\varprojlim R_n .
\]
Since $P_n(0)=(-1)^n$, the same $H_n$ is obtained from $B[q]$. We also write
\[
 R^{(\ell)}=\varprojlim_n(H_n\otimes_B\Z_\ell), \qquad
 R=\prod_{\ell\notin S}R^{(\ell)} .
\]
The endomorphism $\psi_a$ fixes coefficients and sends $q$ to $q^a$ for a positive integer $a$. We use $\psi=\psi_p$. Each such substitution preserves $(P_n)$, since $q^j-1$ divides $q^{aj}-1$. By \emph{completed coefficients} we mean the displayed ring $R$, with coefficient completion taken before the inverse limit.

For an integer $r\ge1$ let $C\in M_r(R)$ be invertible over $R[1/d]$. Choose an integer $c\ge0$ such that $C^\sharp=d^cC^{-1}$ is integral. An integral form consists of a finite projective $H$-module $L$ of rank $r$, an arrow $D:\psi^*L\to L$, and an isomorphism $A:L_R\to R^r$ with
\begin{equation}\label{eq:gauge}
                            AD=C\psi^*(A).
\end{equation}
Here $\psi^*$ is extension of scalars along $\psi$ and $L_R=L\otimes_H R$. We say that $C$ descends if it admits such a form. We will obtain an inverse to $D$ up to $d^c$. In frames, \eqref{eq:gauge} reads $AD=C\psi(A)$. No condition is imposed that $A$ preserve a given image lattice in $R^r$.

For every $m\ge1$ let $z_m$ be the class of $q$ in $K_m=\Q[q]/\Phi_m$ and put $O_m=\Z[z_m]$. Write $K_{m,\ell}=K_m\otimes\Q_\ell$ and $O_{m,\ell}=O_m\otimes\Z_\ell$. These can be products. For $m>1$ prime to $p$ define
\[
 \sigma_m\in\operatorname{Gal}(K_m/\Q),\qquad
 \sigma_m(z_m)=z_m^p,\quad h_m=\ord_m(p).
\]
We use the following notation for the $j$th iterate, the return at order $m$ and the ordered norm, respectively.
\[
 C^{[j]}=C\psi(C)\cdots\psi^{j-1}(C),\quad
 M_{m,\ell}=C^{[h_m]}_\ell(z_m),\quad
 \Nm_m(Y)=Y\sigma_m(Y)\cdots\sigma_m^{h_m-1}(Y).
\]
The subscript $\ell$ selects the coefficient factor. We use \emph{diagonal} for a family obtained by base change from one element of $B[z_m]$ to all coefficient factors. The same convention applies to coefficients of a polynomial. Periodic traces are traces of the returns $M_{m,\ell}$. We take the image of $C^{[j]}$ to be the column module $C^{[j]}R^r$, or $C^{[j]}H^r$ when working over $H$. This is the image of the linearized arrow. Isomorphism of matrices over $R$ means isomorphism of their arrows, as in \eqref{eq:gauge} with an invertible matrix over $R$. Throughout, conjugation by $C^{[j]}$ is taken over
\[
 R[1/\Delta_j],\qquad \Delta_j=\prod_{a=0}^{j-1}\psi^a(d)=\prod_{a=1}^j\Phi_{p^a}(q).
\]
Each factor has an inverse there by the bound on $C^{-1}$. These domains matter even for $C=\diag(d,1)$. The second iterate is singular at a primitive $p^2$th root where $d$ is nonzero.

\begin{thm}[Descent criterion]\label{thm:main}
The matrix $C$ descends if and only if both of the following conditions hold.
\begin{enumerate}
\item\label{it:jet} Put $g=(q^p-1)^{c+1}$ and $T=B[q^{\pm1}]/g$. The reduction of $C$ over $T\otimes_B\bh$ admits a finite projective $T$-model in the sense of \eqref{eq:gauge}. Only the forward arrow enters this condition.
\item\label{it:per} For every $m>1$ prime to $p$ there is $Y_m\in\GL_r(K_m)$ such that $M_{m,\ell}$ is conjugate to $\Nm_m(Y_m)$ over $K_{m,\ell}$ for each $\ell\notin S$. For all but finitely many of these primes the conjugator can be taken in $\GL_r(O_{m,\ell})$.
\end{enumerate}
The exceptional primes in the second condition may depend on $m$. The form can be chosen with an integral arrow $D^\sharp:L\to\psi^*L$ satisfying $DD^\sharp=d^c$ and $D^\sharp D=d^c$ on their respective modules.
\end{thm}

The first test is finite in the cyclotomic direction. It still involves all retained coefficient primes. \Cref{lem:patch} gives an equivalent rational matrix test on that one quotient. The second test uses ordinary conjugacy, with a prescribed type of rational norm. For separable characteristic polynomials the almost-everywhere requirement is automatic once the rational norm is found. Both the truncation exponent and the integral constraint have sharpness examples in \cref{sec:sharp}.

\begin{thm}[Signs in rank two]\label{thm:sign}
Suppose $C_0\in M_2(H)$ is invertible off $d$, and $u\in R$ satisfies $u^2=1$ and $u(1)=1$. Then $uC_0$ descends if and only if its periodic traces are diagonal for every $m>1$ prime to $p$. The criterion includes orders with vanishing trace.
\end{thm}

The sign family is intrinsic. For fixed matrices on one plane, equality of first images, determinant maps and actions by conjugation away from $d$ leaves exactly a sign ambiguity. We prove this below. For example, taking $p=5$ and $B=\Z[1/74]$ gives two contrasting conclusions.
\begin{itemize}
\item With nonzero return trace modulo $1-z_{31}$ as in \cref{sec:families}, one obtains continuum many isomorphism classes with precisely one descending class in the chosen family. All variations can be confined to a single coefficient prime beyond any prescribed finite prefix.
\item An appropriate choice of reference gives continuum many distinct descending classes, all with the same characteristic polynomials at every period and every repeated period.
\end{itemize}
In both examples the determinant, all iterated images, all conjugation maps, the coefficient factor at five and the jets of every order at all five-power roots agree within the family. The second family exists even over $B=\Z$ and can be arranged to preserve an arbitrary finite prefix of a reference matrix of determinant $d$. When two is inverted and $31$ is retained, \cref{thm:joint} combines both phenomena for a single reference while preserving all five-power jets of a given input with trace $-2$ at unity. The constructions and their scope are in \cref{sec:families}. 
Two further distinctions govern these examples. First, for determinant $d$, even with simple diagonal periodic spectra and a successful singular test, the rational norm condition can fail in rank two. Under the same spectral and singular hypotheses, the sharp lower bound for scalar twists of a global matrix of the same determinant rises to eight (\cref{ranks}). The underlying module of any form splits as the sum of its determinant line and a free summand (\cref{split}). We describe the constraint on this line in \cref{fixed}.

Second, an arrow for one power substitution may fail to admit a commuting second arrow invertible off its cyclotomic divisor. If $C\psi_p(D)=D\psi_t(C)$, then the returns of $C$ at $Q$ and $Q^t$ over the same number of steps are conjugate whenever $Q$ is periodic and $D(Q)$ is invertible. We show in \cref{other} that the particular high-order prescriptions used to prove \cref{thm:many,thm:joint} violate the trace consequence for every other retained prime. For $p=5$, $2\in S$, $31\notin S$ and each $N\ge5$, \cref{marked} gives a pair agreeing modulo $P_N$, with the same iterated images and the same Taylor expansions at all odd-order roots. One extends to a commuting system for all retained primes. The other admits no second arrow invertible off the corresponding prime cyclotomic divisor.

\subsection{Background and comparison}
Habiro \cite{Hab} studies evaluation and injectivity in cyclotomic completions. Garoufalidis, Scholze, Wheeler and Zagier \cite{GSWZ} develop arithmetic gluing at roots of unity for number fields. Wagner \cite{Wag} uses a $q$-Hodge filtration to descend a modified $q$-de Rham complex. In the setting of Bouis and Gazda \cite[Construction 3.7]{BG}, power substitutions enter the definition of the Habiro Frobenii between cyclotomic completions. In this paper the base endomorphisms are given. Our problem is to descend a specified matrix and to test the compatibility of arrows on a common module.

Masullo \cite{Mas} studies a chain of local modifications and an obstruction to rationality visible in different coefficient factors. The order-$31$ example in \cref{sec:families} uses a trace invariant under change of basis to exhibit such a discrepancy. The separation in \cref{thm:many} uses the reductions of two specializations of the same integral intertwiner.

At a fixed finite level, intersecting lattices in a rational module is a classical form of adelic patching. See Groechenig \cite{Gro} for a much wider descent formalism. Here the comparisons for patching must be produced from returns and made compatible through all the thickenings. In particular a separate rational similarity at each prime need not yield an adelic comparison. We give the patching and effectivity arguments explicitly.

The logarithmic coordinate near a periodic point turns a power substitution into a dilation, as in the local theory of Mahler systems \cite{Pou}. Periodic products also occur in Di Vizio's arithmetic theory of $q$-difference equations \cite{DiV}. Her curvature test concerns a multiplicative shift and reduction at places. Our power substitution acts on the cyclotomic variable itself. In the proof below the coefficient factor at $p$ forces all the required higher-order linear equations to be invertible, except for finitely many degrees at unity. The singular factor at the first $p$th roots must still be treated before truncation.

Garoufalidis, Radchenko and Wheeler \cite{GRW} study the algebraicity of traces at hyperbolic fixed points for quantum modular cocycles, drawing on \cite{RW}. Our traces come from finite orbits of a power substitution and test arithmetic compatibility across coefficient primes. In \cref{sec:persist} we use a residue calculation to propagate a nonzero trace.

\section{Integral patching and passage to the limit}\label{sec:patch}

For any finite cyclotomic product $a$, with repetitions, $a$ is regular in $H$ and $R$ and reduction modulo $a$ gives the corresponding Laurent polynomial quotient. Indeed $(aP_n)$ and $(P_n)$ are cofinal by the multiplicities of cyclotomic factors. At level $aP_n$ the kernel of reduction modulo $a$ is identified with the quotient by $P_n$ via multiplication by $a$, by monic cancellation. Passing to limits proves the assertions. In particular $C^\sharp$ is well defined, and $H$ injects into $R$ by finite freeness at every level.

\begin{lem}[Patching at one level]\label{lem:patch}
Let $T$ be a finite free commutative $B$-algebra with a $B$-endomorphism $\psi$. Write $T_F=T\otimes_B F$ for coefficient extensions. A matrix $C$ over $T_{\bh}$ has a projective form over $T$ if and only if there are $D\in M_r(T_\Q)$ and, for all retained $\ell$, matrices
\[
 A_\ell\in\GL_r(T_{\Q_\ell}),\qquad A_\ell D=C_\ell\psi(A_\ell)
\]
with $A_\ell\in\GL_r(T_{\Z_\ell})$ for almost all $\ell$. The form has rational module $T_\Q^r$ with lattice
\begin{equation}\label{eq:lattice}
 L=\{x\in T_\Q^r:A_\ell x\in T_{\Z_\ell}^r\ \text{for all retained }\ell\}.
\end{equation}
It recovers the specified local lattices.
\end{lem}
\begin{proof}
A projective module of constant rank over the Artinian algebra $T_\Q$ is free by decomposition into local factors. Choose such a frame of a given form. The frame and its inverse are defined away from finitely many denominator primes, giving necessity.

Conversely, bound the prescribed local lattices between $aT_{\Z_\ell}^r$ and $a^{-1}T_{\Z_\ell}^r$ for one nonzero integer $a$. The finite quotient of the bounding $B$-lattices is the direct sum of its primary parts. Imposing each prescribed subgroup in its own primary part and taking the preimage gives exactly \eqref{eq:lattice} and recovers every local lattice. It is $T$-stable and finite over $B$.

For projectivity, $T$ is Noetherian and $L$ is finitely presented. Each maximal ideal lies over a retained $\ell$. Completing the coefficients at $\ell$ makes $L$ free of rank $r$. For a maximal ideal $\mathfrak m$ over $\ell$, one has
\[
 T_{\Z_\ell}/\mathfrak m T_{\Z_\ell}\simeq
 (T/\mathfrak m)\otimes_B\Z_\ell\simeq T/\mathfrak m,
\]
since $\ell$ kills the residue field. Thus the extended ideal is maximal. To see local freeness directly, choose $r$ generators in the local ring by lifting a basis of the residue vector space. After extension to the completed coefficients and localization above this maximal ideal the surjection is an isomorphism between free modules of the same rank. This extension is faithfully flat, since $\Z_\ell$ is torsion-free over the localized principal ideal domain and the map of local rings is local. The kernel was zero. This proves projectivity. The rational arrow carries $\psi^*L$ into $L$ since this holds on every completed lattice. Both modules are projective and embed in their rationalizations. The local frames assemble over $T_{\bh}$, as is seen on finite free summands.
\end{proof}

\begin{lem}[Effectivity]\label{lem:eff}
A compatible system of finite projective $H_n$-modules $L_n$ of rank $r$ with $L_{n+1}\otimes H_n\simeq L_n$ comes from a finite projective $H$-module of rank $r$. Compatible maps, including maps between substituted modules, pass to the limit. The same assertion for maps holds after extension to $R$.
\end{lem}
\begin{proof}
We supply a uniform bound on the number of generators. Adjoin one cyclotomic factor at a time between $P_n$ and $P_{n+1}$, using the reductions of $L_{n+1}$ at intermediate steps. We construct compatible generating lists of length $r+1$. The first level is free over $B$. For a repeated factor the kernel of reduction has square zero, so every lift of a generating list works.

For a new factor $b=\Phi_j(q)$ and the preceding product $a$, write $\mathcal O_j=B[z_j]$. The element $a$ is nonzero in the domain $\mathcal O_j$, and
\[
             H/(ab)=H/(a)\times_{\mathcal O_j/a\mathcal O_j}\mathcal O_j .
\]
This follows by reducing a multiple of $a$ modulo $b$ to prove the intersection identity. The overlap is finite since multiplication by $a$ on $\mathcal O_j$ has nonzero determinant over $B$. We need $r+1$ generators on the new component with the prescribed residues on the overlap.

For a rank $r$ projective over $\mathcal O_j$, lift the prescribed residues of the first $r$ sections so that they are independent over the fraction field, and have rank at least $r-1$ at every closed point off the overlap. Inductively, after $i-1$ choices the sections are independent away from finitely many points. At the exceptional points off the overlap their rank is at least $i-2$. Prescribe the $i$th section there outside the previous span. The Chinese remainder theorem on the module allows these choices together with the old residues. A further correction by a nonzero element of the product of the imposed ideals times a section ensures generic independence, because the module spans its generic fibre. This starts with a generically nonzero first section. The exceptional set is finite since any nonzero ideal in $\mathcal O_j$ has finite quotient. At the last finitely many failures of full rank off the overlap choose the extra section to complete the span. On the overlap all $r+1$ prescribed residues already generate. This argument also applies if the overlap is zero.

Glue the lists using the fibre product, which applies to a projective summand by projection from a free module. They generate since every prime contains one of the two factors. To lift a splitting of the old surjection, let $f$ be the new surjection, $s$ any lift of the old splitting and $t$ any splitting of $f$. Then $s+t(1-fs)$ is a compatible splitting. Thus compatible idempotents of size $r+1$ define the required projective limit. Their characteristic polynomial is $X(X-1)^r$ throughout and therefore also over $H$. This fixes the rank at every prime. Maps between summands are matrices cut out by the two idempotents and hence pass to limits, also with substitution on an idempotent and after extension to $R$.
\end{proof}

\section{A periodic conjugacy lemma}

Fix $m>1$ prime to $p$, and abbreviate $K=K_m$, $\sigma=\sigma_m$, $h=h_m$. The value $d(z_m)$ is a unit already in $O_m$. In fact if $pe\equiv1\bmod m$, $e>0$, then
\[
               d(z_m)\sum_{j=0}^{e-1}z_m^{pj}=1
\]
by the geometric sum. Thus $C_\ell(z_m)$ and its inverse are integral for every retained $\ell$.

\begin{lem}\label{lem:linear}
Suppose $Y\in\GL_r(K)$ satisfies the norm comparison of \cref{thm:main}. Then one can choose
\[
 X_\ell\in\GL_r(K_{m,\ell}),\qquad X_\ell Y=C_\ell(z_m)\sigma(X_\ell)
\]
at every retained $\ell$, with $X_\ell\in\GL_r(O_{m,\ell})$ for almost all $\ell$.
\end{lem}
\begin{proof}
For fixed $\ell$ the equation cuts out a $\Q_\ell$-linear subspace. After extending to a splitting field the factors indexed by embeddings form cycles of length $h$. On one vertex per cycle choose the given conjugating matrix in the orientation
\[
                X\Nm_m(Y)=M_{m,\ell}X.
\]
Propagate by $\sigma(X)=C_\ell(z_m)^{-1}XY$. The displayed identity is exactly the condition for closing the cycle. This gives an invertible solution over the splitting field. Consequently the polynomial
\[
              X\longmapsto N_{K_{m,\ell}/\Q_\ell}(\det X)
\]
is nonzero on the linear subspace. Since the base field is infinite, it is nonzero at some rational point of this subspace.

For the integral assertion discard primes dividing $m$, the denominators of $Y,Y^{-1}$ and the exceptions in the conjugacy hypothesis. The algebra of integers now splits after a finite unramified extension, by lifting the distinct roots of $\Phi_m$ modulo $\ell$. The given integral conjugator propagates there with invertible reductions. The integral kernel of the linear system is a free $\Z_\ell$-module and formation of that kernel commutes with the flat splitting extension. In a basis of the kernel the norm polynomial thus has nonzero reduction. Its degree is $r[K:\Q]$. For $\ell$ larger than this degree the reduction cannot vanish on every tuple of residue field elements, by induction on the number of variables. Lifting a nonvanishing tuple gives a solution of unit determinant norm and hence an integral inverse.
\end{proof}

\begin{cor}\label{cor:regular}
If the characteristic polynomial of $\Nm_m(Y)$ is separable, equality of the return characteristic polynomials with this one at every retained prime suffices for the norm comparison.
\end{cor}
\begin{proof}
Over a field, matrices with the same separable characteristic polynomial are cyclic and conjugate. For clarity, over a splitting field the sum of eigenvectors in an eigenbasis is cyclic. The determinant of the successive powers applied to a vector is therefore a nonzero polynomial. Over an infinite field it has a nonvanishing value, and the same holds over finite fields of size greater than its degree. Away from the discriminant, the denominators and finitely many small primes, apply this argument over each residue field, then lift the cyclic vectors. The resulting integral cyclic bases put both matrices in the same companion form.
\end{proof}

\section{Proof of the descent criterion}\label{sec:proof}

Necessity of the first test is reduction. For the second, specialize a form to $K_m$, choose a rational frame, and call the resulting matrix $Y_m$. The $h_m$th iterate of \eqref{eq:gauge} telescopes to ordinary conjugacy since $\sigma_m^{h_m}=1$. The frame and its inverse are integral away from finitely many primes. Invertibility of $Y_m$ follows from the local comparisons.

For sufficiency we first construct rational matrices and comparisons on all formal branches. We will then intersect lattices. All statements of integrality away from finitely many primes in the formal argument refer to a fixed finite set of branches and a fixed finite precision.

\subsection{Coordinates and a bound on denominators}
Over $\Q$ the Chinese remainder theorem gives
\begin{equation}\label{eq:crt}
    H_n\otimes\Q=\prod_{m\le n}K_m[t]/t^{\lfloor n/m\rfloor},
                          \qquad q=z_m\exp(t)
\end{equation}
with $K_1=\Q$ and $z_1=1$. The formula follows since each root is simple in its cyclotomic polynomial and $q-z_m$ has a simple zero in the indicated parameter. Equivalently a rational polynomial vanishing to order $j$ there is divisible by $\Phi_m^j$. Dimensions agree. At each fixed $n$ both the coordinate change and its inverse have only finitely many denominator primes, being rational linear maps in finite bases. The same formulas hold after extending coefficients to $\Q_\ell$. We use rational coordinates separately at each finite level.

On a branch of order $m$ the source is the branch of order $m'=m/(m,p)$, by the map $z_{m'}\mapsto z_m^p$, $t\mapsto pt$. Denote this map by $\theta_m$. It respects the truncations since $\lfloor n/m'\rfloor\ge\lfloor n/m\rfloor$. For $m$ prime to $p$ its action on coefficients is $\sigma_m$, including the identity at $m=1$. Write $C_{m,\ell}(t)$ for the local matrix in these coordinates. We seek rational $D_m(t)$ and invertible local series $A_{m,\ell}(t)$ satisfying
\begin{equation}\label{eq:formal}
            A_{m,\ell}D_m=C_{m,\ell}\theta_m(A_{m',\ell}).
\end{equation}
For brevity we occasionally suppress $\ell$ on the local matrices.

\subsection{Periodic orders greater than one}
Choose $Y=Y_m$ as in the second test, put $D_m=Y$ constant, and take $X_\ell$ from \cref{lem:linear}. Write $A_{m,\ell}=X_\ell V_\ell$, $V_\ell(0)=I_r$. Its equation is
\[
 V_\ell Y=\widetilde C_\ell\,\sigma_m(V_\ell)(pt),\qquad
 \widetilde C_\ell=X_\ell^{-1}C_{m,\ell}\sigma_m(X_\ell),\qquad
 \widetilde C_\ell(0)=Y .
\]
In each degree $j\ge1$ the linear operator to invert on $M_r(K_m)$ is
\begin{equation}\label{eq:op}
                  I-p^j\mathcal F,\qquad
                  \mathcal F(V)=Y\sigma_m(V)Y^{-1}.
\end{equation}
It is an operator over $\Q$. At the coefficient prime $p$, conjugation by $X_p$ identifies $\mathcal F$ with the corresponding operator for $C_{m,p}(0)$. Indeed the initial equation $X_pY=C_{m,p}(0)\sigma_m(X_p)$ intertwines the operators by $V\mapsto X_p V X_p^{-1}$. The operator for $C_{m,p}(0)$ preserves the matrix lattice over $O_{m,p}$ since $d(z_m)$ is a unit. The geometric series for \eqref{eq:op} converges over $\Q_p$. The rational determinant is therefore nonzero. This also proves invertibility over every $\Q_\ell$, without diagonalizing any return.

The same rational inverse is used at every $\ell$. It introduces only finitely many denominator primes for each $j$. Recursing, the coefficients of $A_{m,\ell}$ and its inverse through each fixed degree are integral almost everywhere. This is where normalization by the initial intertwiner matters, since the original $C_{m,\ell}$ can vary with $\ell$.

\subsection{The fixed point and the singular branch}
By the first test and \cref{lem:patch}, there are rational matrices modulo $g$ and local comparisons integral almost everywhere. After \eqref{eq:crt} for this quotient they give jets through degree $c$ at $1$ and $z_p$. Lift the two rational matrices to polynomials $D_1(t)$ and $D_p(t)$ in the corresponding fields. We have, with invertible local jets,
\begin{align}
 A_{1,\ell}D_1&\equiv C_{1,\ell} A_{1,\ell}(pt)\pmod {t^{c+1}},\label{eq:one}\\
 A_{p,\ell}D_p&\equiv C_{p,\ell} A_{1,\ell}(pt)\pmod {t^{c+1}}.\label{eq:sing}
\end{align}
In particular $Y=D_1(0)$ is invertible because $d(1)=p$ is nonzero in the coefficient fields. Extend \eqref{eq:one} to all degrees. Normalizing by $A_{1,\ell}(0)$ as before, the coefficient operator at $j>c$ is $I-p^j\operatorname{Ad}_Y$. The higher terms of $D_1$ contribute only known terms. At $p$, $C_{1,p}(0)$ and $p^cC_{1,p}(0)^{-1}$ are integral. Thus $p^j\operatorname{Ad}_{C_{1,p}(0)}$ sends the matrix lattice into $p$ times itself. Rational invertibility and the same finite-denominator argument apply. This produces the full $A_{1,\ell}$ without changing the prescribed jet.

At the singular branch put $W=C_{p,\ell} A_{1,\ell}(pt)$. Its inverse has pole order at most $c$ since $d$ has a simple zero at $z_p$. For any invertible lift $\widetilde A$ of the second jet we have
\[
 \widetilde A D_p=W+t^{c+1}E
          =W(I_r+t^{c+1}W^{-1}E).
\]
The rightmost factor is congruent to the identity modulo $t$. Hence $D_p$ is invertible as a Laurent matrix and $D_p^{-1}$ has pole order at most $c$. These statements hold over $K_p=\Q(\zeta_p)$ by rationality. Replace the lift by
\[
           A_{p,\ell}=W D_p^{-1}
                    =\widetilde A-t^{c+1}E D_p^{-1}.
\]
It is regular with invertible constant term and satisfies the exact equation. Its higher coefficients need not equal those of the initial jet. Only existence of an isomorphism was imposed in the finite test. Rationality of $D_p^{-1}$ and integrality of $W$ at each fixed precision almost everywhere give the desired bound on denominators, also for the inverse by using $D_pW^{-1}$. For a product involving a pole of order at most $c$, a regular factor through degree $N+c$ suffices for precision through $N$. Here $W^{-1}$ uses $C^\sharp$ and the rational series $d^{-c}$.

\subsection{The other orders and the lattice}
For all remaining $m$ divisible by $p$ take $D_m=I_r$ and, inductively on the $p$-part, set
\[
                    A_{m,\ell}=C_{m,\ell}\theta_m(A_{m/p,\ell}).
\]
As $m\ne p$, $d$ does not vanish at this branch. The displayed series and its inverse are regular and have the same integrality property. This constructs \eqref{eq:formal} everywhere.

Set $D_m^\sharp=d^cD_m^{-1}$ in the formal coordinates. These are rational regular series even at $m=p$. Inverting the formal equations first in Laurent series and clearing the possible pole gives
\[
        \theta_m(A_{m',\ell}) D_m^\sharp=C^\sharp_{m,\ell} A_{m,\ell}.
\]
All terms are regular. This argument clears the pole before passage to any nonreduced quotient.

Truncate via \eqref{eq:crt}. At a fixed $n$ only finitely many coefficients and finitely many orders occur. Thus we obtain comparisons $A_{n,\ell}$ over $H_n\otimes\Q_\ell$ integral with their inverses almost everywhere. Here $n$ indexes the whole truncation. Apply \cref{lem:patch} to obtain $L_n$. The equation for $D^\sharp$ likewise makes this second map integral from $L_n$ to $\psi^*L_n$. The pullback is projective, so checking integrality in its rational ambient space is legitimate. The two compositions equal multiplication by $d^c$.

Reduction carries $L_{n+1}$ into $L_n$ by \eqref{eq:lattice}. The induced base change map is an isomorphism, since on each coefficient completion it is the standard reduction in the compatible local frames. Its kernel and cokernel are finite $B$-modules, so the local tests suffice. All arrow equations are compatible. By \cref{lem:eff} they give $L,D,D^\sharp$ and the completed isomorphism in \eqref{eq:gauge}. This proves \cref{thm:main}.\hfill$\square$

\section{Two sharpness results}\label{sec:sharp}

We record an elementary decomposition used in several examples. At a coefficient prime $\ell$, a root of $\Phi_{a\ell^j}$ modulo $\ell$, with $\ell\nmid a$, has exact order $a$. Indeed for $j>0$ reduction gives $\Phi_a^{\ell^j-\ell^{j-1}}$ by the cyclotomic quotient identity. Roots of $\Phi_a$ are simple. Hence products of factors of different prime-to-$\ell$ orders are comaximal over $\Z_\ell$, by finite freeness and reduction. Within each order the distinct irreducible factors correspond to Frobenius orbits of residual roots. The corresponding idempotents lift uniquely to the finite $\Z_\ell$-algebra at each level. To see this, lift through successive powers of $\ell$ using the invertible derivative $2e-1$ of $e^2-e$ at an idempotent. Compatibility follows from uniqueness. Each lifted local factor has only one maximal ideal and the coefficient rings commute with products by monic division. We may thus prescribe constants $0$ or $1$ independently on residual Frobenius orbits at each coefficient prime, including all thickened orders above the orbit.

\subsection{One less degree does not suffice}
For each $c\ge1$, let $e\in R$ be the idempotent of the residual point $1$ at the coefficient prime $p$, zero at every other coefficient prime. Put
\[
               C=\diag(d^c,1)+e(q^p-1)^cE_{21}.
\]
The determinant is $d^c$ and the bound is $c$. Modulo $(q^p-1)^c$ this is the global diagonal model $D=\diag(d^c,1)$. Every periodic test for $m>1$ agrees with that model, since prime-to-$p$ orders are preserved on reduction at $p$.

Suppose a global form exists. In a rational frame at unity through degree $c$ it is isomorphic to $D$ already over $\Q$. Indeed it is so at any retained coefficient prime other than $p$. The intertwining equations on the truncated series are rational linear equations and invertibility of the constant matrix is the nonvanishing of a determinant polynomial on their kernel. Thus a rational solution exists. If the rational jet is $F$ with comparison $GF=D\psi(G)$ and $A_{1,p}F=C\psi(A_{1,p})$, then $X=A_{1,p}G^{-1}$. At coefficient $p$ this gives
\[
             X(t)D(t)=C(t)X(pt)\pmod{t^{c+1}},\qquad q=\exp(t).
\]
The constant matrix is diagonal with first entry $a\ne0$. At degree $j<c$ the lower-left coefficient vanishes successively since $p^c-p^j\ne0$. At degree $c$ that equation reads
$p^c X_{21,c}=p^c a+p^c X_{21,c}$, a contradiction. In particular the exponent in \cref{thm:main} is sharp even in rank two.

\subsection{Rational comparisons without lattice bounds}
Assume $2\in S$ and $p$ odd. Even and odd orders split over $B$ by the Chinese remainder theorem since parity is preserved at every retained prime. More explicitly, on a finite truncation a maximal ideal containing both products would reduce them to polynomials with a common root, which is impossible. The splittings are compatible and $\psi$ preserves them.

On odd orders take $C=\diag(d,1)$. On even orders set
\[
                   C_\ell=\diag(d,1)(I_2+\ell E_{12}).
\]
The first test holds. At every even periodic order we have rational twisted comparisons with the matrix obtained by replacing $\ell$ by $1$, by conjugation with $\diag(\ell,1)$. At order two the period is one, $d(-1)=1$ and the local matrix is $I_2+\ell E_{12}$. It reduces to the identity at every retained $\ell$. An integral conjugacy almost everywhere would force a rational representative to reduce to the identity almost everywhere and hence to be the identity. But the local matrices are nonidentity over the fields. Thus the integral clause cannot be dropped.

This gives two arrows with different descent behaviour and identical periodic characteristic polynomials. Indeed both matrices are upper triangular with the same diagonal on the even part. They also agree on every jet of $p$-power order. Their iterated images agree since all $\Phi_{p^j}$ are units on the even part. The global arrow with multiplier $1$ uses the same parity splitting of $H$.

\section{Descent of the rank-two ambiguity}\label{sec:sign}

Suppose two rank-two matrices over $R$, invertible off $d$, have the same first image, the same determinant and the same conjugation on the full matrix algebra after inverting $d$. Both give isomorphisms from the source onto their image, since $d$ is regular. Their ratio on the source is an automorphism commuting with every matrix unit after inversion, hence already over $R$ by regularity. It is scalar, and equality of determinants makes the scalar a sign $u$, meaning $u^2=1$. Conversely a sign preserves the integral images and determinants and the conjugation action over $R[1/\Delta_j]$ for every iterate $j$, as its iterated products are central units squaring to one. Equality at unity forces $u(1)=1$ by inverting $p$ there, then using torsion-freeness.

\begin{proof}[Proof of \cref{thm:sign}]
Necessity follows because the traces of projective endomorphisms belong to the scalar ring and commute with base change. Explicitly one may extend the endomorphism by zero on a projective complement and use the ordinary matrix trace. At a periodic point the substitution after $h_m$ steps fixes the fibre, so a change of basis acts on the return by ordinary conjugacy.

Choose $c$ bounding the inverse of $C_0$. Modulo $(q-1)^{c+1}$ the sign equals one. This can be checked after passage to the rational jets at each coefficient prime, where a square root of one with constant term one is one. The integral jet algebra injects there by finite freeness. Hence $\psi(u)=1\bmod (q^p-1)^{c+1}$ and $u I_2$ carries $C_0$ to $uC_0$ in the first test.

For $m>1$ prime to $p$, put $h=h_m$, $Y=C_0(z_m)$, $M=\Nm_m(Y)$ and $\tau=\tr M$. The local returns are $\epsilon_\ell M$ with $\epsilon_\ell^2=1$ in the respective product algebras. Let $\tau'$ be the diagonal trace. Then $(\tau')^2=\tau^2$ in $K_m$, hence $\tau'=\pm\tau$.

If $h$ is even then $\tau'=\tau$. Indeed at the coefficient prime $p$ every primitive $m$th root lies in an unramified extension and the substitution on the root is the arithmetic Frobenius. The specialized sign in each field is a rational sign and is fixed by this automorphism. Its $h$-fold product is therefore one. The map from $K_m$ to $K_{m,p}$ is injective.

Choose $b\in\{1,-1\}$ with $b^h\tau=\tau'$, using $b=1$ when $\tau=0$. We claim that $bY$ works in the second test. Where $\epsilon_\ell=b^h$ there is nothing to check. A different sign on any field factor forces $\tau=0$. An invertible traceless matrix of size two in characteristic zero is nonscalar. Choose $v$ over $K_m$ with $v,Mv$ a basis. Since $M^2=-(\det M)I_2$, the involution with diagonal $(1,-1)$ in this basis conjugates $M$ to $-M$. This single rational conjugator is integral with integral inverse outside finitely many primes. It may be used separately on each factor, which are integrally split as a product of local rings away from the discriminant. This proves the norm comparison and \cref{thm:main} applies.
\end{proof}

If $\tr C_0(1)\ne0$, one may instead ask that the trace at unity be diagonal. That forces $u(1)$ to be a common sign, absorbed in $C_0$. The following example explains the need for care when the trace at unity vanishes.

\begin{exam}[The first singular kernel]\label{ex:augmentation}
Take $p=5$, $S=\{2,37\}$ and
\[
                        C_0=\mat{q-1}{1}{-d}{0}.
\]
Negate precisely the coefficient-$3$ factor on the residual orbit $1$. All periodic traces agree with the original ones. The trace at unity vanishes and the only other affected orders are $3^a$, $a\ge1$, where the period of $5$ is even. Nonetheless this twist does not descend.

In fact let $U=C_0(1)$ and $L=\ker C_0(z_5)=\langle(1,1-z_5)\trans\rangle$, where the superscript denotes transpose. If a form existed, choose a rational frame at unity and write $V$ for the value of the descended arrow in this frame, and $L'$ for its first kernel in the source over $K_5$. Since $z_5^5=1$ the same frame at unity identifies that source. At coefficient primes $5$ and $3$ respectively, invertible solutions would exist to
\[
                  X_\pm V=\pm U X_\pm,\qquad X_\pm L'\subset L .
\]
Each system is rational linear by expanding the second condition in a $\Q$-basis of $K_5$ and using the entire local algebra. As before the determinant polynomial gives invertible rational solutions. Then $X_-X_+^{-1}$ anticommutes with $U$ and preserves $L$. A rational nonscalar matrix fixing a line of finite slope makes that slope a root of a nonzero polynomial of degree at most two, by cross multiplication. The slope $1-z_5$ has degree four. A nonzero scalar cannot anticommute with $U$.
\end{exam}

\subsection{When the traces also classify signs}

Assume $2\in S$, hence $p$ is odd. At each retained $\ell$, label the local factors by the Frobenius orbits $x=[z]$ of nonzero elements in $\overline{\F}_\ell$. The idempotent construction of \cref{sec:sharp} shows that a sign is a freely chosen sign on each label. Indeed a sign is constant on a local ring with two invertible. Every label occurs and $\psi$ sends values by precomposition with $\rho([z])=[z^p]$. All orbits of this map are eventually periodic. A cycle $Z$ consists of labels of one order $m$ prime to $\ell p$. Set $h_1=1$ and define
\[
 k_Z=|Z|,\qquad e_Z=h_m/k_Z,\qquad
                   s_Z(u)=\prod_{x\in Z}u_x.
\]
At a geometric point of that order lifting a vertex of $Z$, the sign in the full return is $s_Z(u)^{e_Z}$. In general $k_Z$ is shorter than the geometric period.

\begin{lem}\label{lem:scalar}
There is a scalar $b\in R^\times$ with $u=b/\psi(b)$ if and only if $s_Z(u)=1$ on every cycle with $e_Z$ odd.
\end{lem}
\begin{proof}
Necessity follows by telescoping at the geometric point. For the converse we describe scalar constants on a residual label explicitly. A label of order $m$ and residue degree $f$ admits the unramified coefficient ring of degree $f$ over $\Z_\ell$ as constants. Indeed in each lifted local factor the given residual root lifts uniquely to an $m$th root of unity by the unit derivative. One first lifts through the nilpotent radical modulo $\ell$, then through the powers of $\ell$. Evaluating at the corresponding characteristic-zero root identifies the resulting subring with $\Z_\ell[\widetilde z]$. More explicitly the irreducible factor of $X^m-1$ over the residue field lifts uniquely as a monic factor by successive coprime factor lifting. Its quotient is finite free, has the indicated residue field and injects into the local factor by evaluation back at $\widetilde z$. The lifts are compatible at every level. Equivariant lists of these constants give elements of $R$ by the finite product decompositions.

On a cycle, the map after $k_Z$ substitutions acts on constants by an unramified automorphism $\sigma$ of order $e_Z$, as it takes $\widetilde z$ to $\widetilde z^{p^{k_Z}}$. To solve $b=u\psi(b)$ around this cycle one must solve $b=s_Z(u)\sigma(b)$ at one vertex. For positive sign take $1$. For negative sign $e_Z$ is even. In the residue field choose an element fixed by $\sigma^2$ and moved by $\sigma$, using the subfields of a finite field. Lift it multiplicatively (zero lifts to zero) and subtract its $\sigma$-image. The difference is an anti-invariant unit. Along the cycle the constant maps are isomorphisms, so the equation now determines compatible values. On vertices leading into a cycle define $b$ successively by the same equation in order of distance from the cycle. Pulling back a unit constant gives a unit constant. The assembled element and its inverse are defined at all levels.
\end{proof}

\begin{prop}\label{prop:nonzero}
Suppose $\tau_m=\tr C_0^{[h_m]}(z_m)\ne0$ for every $m>1$ prime to $p$. Among normalized sign twists, isomorphism by an arbitrary invertible matrix is equivalent to equality of the signs $s_Z$ on the cycles of odd $e_Z$. It is also equivalent to equality of all periodic traces.
\end{prop}
\begin{proof}
A different sign on such a cycle changes the trace at the corresponding geometric root. Nonzero elements of $K_m$ remain nonzero under each field embedding. The augmentation signs are already fixed. Conversely the quotient of the two signs satisfies \cref{lem:scalar}, and the resulting scalar change of basis is an isomorphism.
\end{proof}

\begin{cor}\label{cor:count}
In the setting of \cref{prop:nonzero} the descending normalized classes are indexed freely by one sign for each $s>1$ supported on $S$ with $h_s$ odd. In particular for $p=5$ and $S=\{2,37\}$ there are four such classes. Fixing the entire coefficient-$p$ matrix to be the original one leaves only one descending class.
\end{cor}
\begin{proof}
For a descending twist let $a_m\in\{\pm1\}$ be the ratio of periodic traces, with $a_1=1$. For a retained $\ell\mid m$ put $n=m/\ell^{v_\ell(m)}$. At coefficient $\ell$ the residual root has order $n$. Following its label through $h_m$ steps therefore gives $a_m=a_n^{h_m/h_n}$. Iteration reduces to the $S$-part $s$ of $m$. Also $a_s=1$ if $h_s$ is even by the coefficient-$p$ argument. Conversely, split $H$ into components of fixed $S$-part by the Chinese remainder theorem at each level. Distinct parts remain distinct in every retained residue characteristic. Assign the desired sign on each odd-period part and $1$ elsewhere. This global scalar is fixed by $\psi$ and realizes all the required ratios. Distinct lists are distinguished by a trace. Equality of traces suffices by \cref{prop:nonzero}. Since $\ord_8(5)=2$ and $\ord_{37}(5)=36$, only $s=2,4$ contribute in the example. With the whole $p$ factor fixed every diagonal trace must equal the original.
\end{proof}

\section{Families with indistinguishable integral data}\label{sec:families}

\subsection{Separation on an orbit of length three}

Take $p=5$ and $B=\Z[1/74]$. Put
\[
           C_0=\mat{-1}{1}{1-d}{-1},\qquad
           V=C_0(1)=\mat{-1}{1}{-4}{-1}.
\]
In fact any integral two by two matrix of determinant $d$ and value $V$ works here. For a subset $J$ of the primes outside $\{2,5,31,37\}$ take $u_J=-1$ at coefficient $\ell\in J$ on all residual roots of order $31$ and $+1$ elsewhere. This assigns the same sign at orders $31\ell^a$ for every $a\ge0$, with all multiplicities. At order 31 the geometric period is three. Reduction of the original return trace modulo $z_{31}-1$ gives
\[
                     \tr(V^3)=(-2)^3-3\cdot5(-2)=22\bmod31.
\]
Thus this trace is nonzero and the twist changes its sign precisely in the coefficient factors chosen by $J$. The family has $2^{\aleph_0}$ pairwise nonisomorphic members. Exactly the empty choice descends, because any diagonal trace would be fixed by its value in the entire coefficient-$5$ factor. All matrices have the same determinant, conjugation action and iterated images. The signs are positive on the whole coefficient-$5$ factor and on every jet of every order $5^j$, including $j=0$.

\subsection{Continuum many descending arrows with identical periodic spectra}

Periodic traces can fail to distinguish descending objects even over the integral ring with no primes inverted. This excludes a possible explanation by decomposition of the global base. In fact $H$ for $B=\Z$ has no nontrivial idempotents. The values of an idempotent on each primitive order are zero or one in a domain, and agree at orders $m$ and $m\ell$ by reduction at $\ell$. Thus they are constant, and the same is true on all thickenings since idempotents lift uniquely through nilpotents. Injectivity into the rational branches at every finite level proves the claim.

\begin{thm}\label{thm:many}
Let $p=5$ and let $B$ be any localization as in \cref{thm:main}, including $\Z$. Start with any $C_*\in M_2(H)$ of determinant $d$, and fix a finite prefix $P_{N_0}$, $N_0\ge5$. There exists $C_0\in M_2(H)$ congruent to $C_*$ on that prefix, with the same determinant and first image, having $2^{\aleph_0}$ pairwise nonisomorphic normalized sign twists over $R$ all of which descend. They have identical characteristic polynomials at all periodic points and all repetitions of the period. Their determinant maps, conjugation actions and images for every iterate agree. They coincide on the coefficient-$5$ factor and on every jet at every root of $5$-power order.
\end{thm}

\begin{proof}
We construct a succession of pairs of orders at which an integral intertwiner would have incompatible reductions.

\smallskip\noindent\emph{Choice of the pair.}
Suppose the matrix is fixed modulo $P_N$, with $N\ge N_0$ larger than all primes in $S$. Enlarge the initial prefix using $C_*$ if necessary. Choose distinct odd primes $r,s>N$ and set
\[
            h=rs,\qquad m=(5^h-1)/4.
\]
Then $m$ is odd and $\ord_m(5)=h$, since $5^{h-1}-1<m$. There are at least two distinct prime divisors of $m$ greater than $N$. Indeed any prime dividing $(5^r-1)/4$ is odd of order $r$ for the base $5$, and the analogous assertion holds for $s$. Thus for every prime $l$ the prime-to-$l$ part of $m$ is greater than $N$.

Choose a prime $\ell$ with $\ord_\ell(5)=4m$. Here is an elementary verification of existence. Put $n=4m$. A prime $l$ dividing $\Phi_n(5)$ is neither $5$ nor $2$, the latter by the residual order calculation. If $t=\ord_l(5)<n$, then $n=t l^a$ with $a\ge1$. Such an $l$ must be the largest prime divisor of $n$ since $t\mid l-1$. Its exponent in $\Phi_n(5)$ is at most one by the binomial identity
\[
 v_l(5^{t l^a}-1)-v_l(5^{t l^{a-1}}-1)=1.
\]
On the other hand $\Phi_n(5)>4^{\phi(n)}>n$, where $\phi$ denotes Euler's function. The first inequality follows from absolute values of complex factors, and the second from $\phi(n)\ge\sqrt{n/2}$ by the prime-power formula. This proves existence. In particular $\ell\equiv1\bmod 4m$, $\ell>N$, and $h'=\ord_{m\ell}(5)=\operatorname{lcm}(h,4m)$ is divisible by four. Since $h$ is odd, $h'/h$ is even. These facts give $J^{h'}=I_2$ for the matrix $J$ below and a positive return sign at every higher order $m\ell^a$ with $a\ge1$.

\smallskip\noindent\emph{Simultaneous prescription.}
The product $b=\Phi_m\Phi_{m\ell}$ is comaximal with $P_N$ by the residual orders just proved. In $H/b$ put
\[
 J=\mat{0}{-1}{1}{0},\quad
 F(q)=\diag((q-1)^{-1},1),\qquad
 U(q)=\Phi_\ell(qJ)\Phi_\ell(-qJ)^{-1}.
\]
Prescribe the matrix
\begin{equation}\label{eq:special}
                       F(q) U(q) J F(q^5)^{-1}.
\end{equation}
All inverses exist. Both $q-1$ and $q^5-1$ are units by the choice of orders. To see the other unit assertion, the determinants of $\Phi_\ell(\pm qJ)$ are equal, and at a primitive root $z$ of either order they are the product of the values at $iz,-iz$, where $i^2=-1$. At order $m$ both values are one. At order $m\ell$ the values are
\[
                 \frac{1\mp i z^\ell}{1\mp i z}.
\]
The roots in the numerator and denominator have orders $4m$ and $4m\ell$, respectively. Both orders have at least two distinct prime factors. Thus one minus each root is an algebraic unit, as no reduction can have order one. The determinant is a unit already in $B[z]$ by its integer norm. Being a unit on both branches suffices by testing maximal ideals. In particular $\det U=1$ and \eqref{eq:special} has determinant $d$.

The old matrix is invertible modulo $b$, and its inverse times the new prescription has determinant one there. Prescribe this right multiplier modulo $b$ and identity modulo $P_N$. The combined matrix lifts to $\SL_2(H)$. For completeness, adjoin cyclotomic factors one at a time. At repetitions lift through the square-zero kernel and correct one column by the inverse determinant. For a fresh factor use the fibre product in \cref{lem:eff}. Over the finite overlap every determinant-one matrix is elementary by pivoting on a unit over each local factor. Diagonal corrections use
$W(a)W(-1)=\diag(a,a^{-1})$ for $W(a)=(I+aE_{12})(I-a^{-1}E_{21})(I+aE_{12})$.
Lift the elementary entries to the new component, glue and continue to the limit. Right multiplication by the lift preserves the image. Enlarge $N$ to $m\ell$ and repeat. The successive right multipliers and their inverses stabilize in product modulo every $P_n$. Thus the limit $C_0$ has the required first image and prefix.

\smallskip\noindent\emph{The two returns.}
In $F$-coordinates the order-$m$ return is $J^h=\pm J$, of trace zero. The order-$m\ell$ return lies in the span of $I_2,J$. We claim that its coefficient of $J$ is nonzero. We check this in one complex embedding. Put
\[
               z=\exp(2\pi i\cdot39/m),\qquad x_j=z^{5^j}.
\]
This is a primitive $m$th root since $\gcd(5^h-1,5^4-1)=4$ and $156\mid 5^4-1$. Each $x_j$ has argument strictly between $0$ and $\pi/2$ modulo $2\pi$. Indeed $39/m=156/(5^h-1)$ has a repeating base-five expansion with a block of length $h$ containing four ones and otherwise zeros, since $156=1+5+25+125$. Each cyclic shift is positive and strictly less than $0.\overline{1}_5=1/4$. Thus $|(1-i x_j)/(1+i x_j)|>1$.

At $q=zw$ with $w$ a primitive $\ell$th root, the eigenvalue contributed by $U(q^{5^j})$ on the $i$-eigenspace of $J$ equals
\[
            \frac{1-i x_j}{1+i x_j}
            \frac{1+i x_j w^{5^j}}{1-i x_j w^{5^j}} .
\]
Since $\gcd(4m,\ell)=1$, we have $[\Q(i,z,w):\Q(i,z)]=\phi(4m\ell)/\phi(4m)=\ell-1$. The factor $i^{h'}$ from $J$ has norm of modulus one. Under the norm from $\Q(i,z,w)$ to $\Q(i,z)$ the second quotient contributes one, because $w$ runs over all primitive $\ell$th roots, and $\Phi_\ell(\pm i x_j)=1$. The first contributes its $(\ell-1)$st power. The norm of the full eigenvalue has modulus greater than one, whereas the other eigenvalue is its inverse. They are distinct. The assertion about the coefficient of $J$ follows, and holds at every primitive root by rationality and conjugacy.

\smallskip\noindent\emph{Integral separation.}
At coefficient $\ell$ choose one residual root of order $m$. Its label is a singleton. Change the sign there, or leave it unchanged, independently at every stage since the primes $\ell$ are distinct. The only affected orders at this prime are $m\ell^a$. At order $m$ the sign changes the return on the selected cycle by $-1$, preserving its characteristic polynomial since its trace is zero. At $a\ge1$ the period is a multiple of $h'$, so the return sign is positive. Repetitions preserve the equalities. By \cref{thm:sign} every twist descends. The claimed common integral data follow from the support and centrality of the signs.

If two choices differ at this stage, evaluate a putative intertwiner in $F$-coordinates at the order-$m$ lift of the chosen root and at an order-$m\ell$ root reducing to the same point. Such a second lift is obtained by multiplication by a primitive $\ell$th root. At the first point the intertwiner must anticommute with $J$, and at the second it must commute with $J$ by the nonscalar return just proved. More explicitly, for the second return $\alpha I_2+\beta J$ we cancel $\beta\ne0$ in $\beta[X_F,J]=0$ in the characteristic-zero field, with $X_F$ denoting the intertwiner in the indicated coordinates. Only then do we reduce the integral equality $[X_F,J]=0$. In fact $\beta$ reduces to zero since the length $h'$ product at the common residual root is $J^{h'}=I_2$. The two reductions are the same since the original intertwiner is integral and $q-1$ is a unit at the common residual point. The common reduction would both commute and anticommute with $J$ in odd characteristic. It would be zero, contradicting invertibility. This separates every two choices.
\end{proof}

\subsection{Varying the reference without changing its first image}

Here is a complementary construction in which every nontrivial periodic order has nonzero trace. In particular nonvanishing in \cref{prop:nonzero} is compatible with a specified first modification.

\begin{prop}\label{prop:deform}
For any $C_0\in M_2(H)$ with $\det C_0=d$, there exist continuum many global matrices with the same determinant, value at unity and first image, whose periodic traces are nonzero at every order $m>1$ prime to $p$. Two distinct choices have traces differing even up to sign at some such order.
\end{prop}
\begin{proof}
Proceed through the orders $m>1$ prime to $p$ in increasing order. Write $g=dP_{m-1}$, so $g(z_m)\ne0$. At the current step multiply the current matrix $C$ on the left by
\[
                I_2+t g v\lambda,\qquad
         v=(1,n)\trans,\quad \lambda=(-n,1),\qquad t,n\in\Z .
\]
This has determinant one and inverse given by $-t$. Both reduce to the identity modulo $d$, so they preserve $\im C$, which contains $dH^2$. The value at unity and all earlier prescribed branches are unchanged.

If $C(z_m)$ is scalar, a preliminary nontrivial transvection of this form makes it nonscalar. It is invertible there. Choose $n$ from $0,1,2$ avoiding its at most two eigenlines. Put $y_j=z_m^{p^j}$. In the trace of the new return the leading coefficient in degree $h_m$ of $t$ is
\[
                 \prod_{j=0}^{h_m-1}g(y_j)\lambda C(y_j)v .
\]
This follows from the rank-one product formula and is nonzero by Galois conjugacy. Thus two integer parameters can be chosen giving nonzero values different up to sign. Continue on each path. The products of all multipliers and their inverses stabilize modulo each $P_N$, so each path gives a global matrix with the asserted image. The first differing choice distinguishes two paths permanently.
\end{proof}

\subsection{Propagation to arbitrarily high orders}\label{sec:persist}

The order-$31$ computation above can be made at one fixed coefficient prime, while moving the order of the periodic point. For this purpose it suffices to know the characteristic polynomial at unity. We give a general version.

\begin{prop}[Persistence at prime-power orders]\label{prop:persist}
Let $C_0\in M_r(H)$ be invertible off $d$, put $V=C_0(1)$ and fix an odd prime $l\notin S\cup\{p\}$. Write
\[
 h_l=\ord_l(p),\quad e=v_l(p^{h_l}-1),\qquad h_{l^a}=\ord_{l^a}(p),\quad
 \tau_a=\tr\big(C_0^{[h_{l^a}]}(z_{l^a})\big).
\]
Here $\tau_a$ lies in $B[z_{l^a}]$. For every $a\ge1$ one has
\[
 h_{l^a}=h_l\,l^{\max(0,a-e)},\qquad
 \tau_a\equiv\tr(V^{h_l})\pmod{1-z_{l^a}} .
\]
In particular $\tr(V^{h_l})\not\equiv0\bmod l$ guarantees $\tau_a\ne0$ in characteristic zero for every $a\ge1$.
\end{prop}
\begin{proof}
A power congruent to one modulo $l$ has exponent a multiple of $h_l$. For $u$ prime to $l$ the binomial expansion gives $v_l(p^{h_l u}-1)=e$. Each further raising to the $l$th power increases this valuation by exactly one since $l$ is odd. This proves the period formula.

Reduction by $1-z_{l^a}$ identifies the residue ring with $B/lB=\F_l$ since $\Phi_{l^a}(1)=l$. Every factor specializes to the reduction of $V$. This statement holds for elements of the completion by first using a common polynomial representative modulo $P_{l^a}$. Over a field of characteristic $l$ one has $\tr(W^{l^j})=\tr(W)^{l^j}$ by triangularization over an algebraic closure, including when $W$ has nontrivial Jordan blocks. Apply this to $W=V^{h_l}$ and use the identity action of Frobenius on $\F_l$.
\end{proof}

\begin{cor}[One coefficient prime and any fixed prefix]\label{cor:oneprime}
Suppose $r=2$, $h_l$ is odd and $\tr(V^{h_l})\ne0\bmod l$. Fix a single prime $\ell\notin S\cup\{p,l\}$ and $N\ge1$. There are $2^{\aleph_0}$ pairwise nonisomorphic normalized sign twists of $C_0$ over $R$, all equal to $C_0$ modulo $P_N$ and on every coefficient factor except possibly $\ell$. They agree on all jets at every $p$-power root, and preserve the integral images, determinants and conjugation actions on the stated domains at every step. Exactly one of these classes descends.
\end{cor}
\begin{proof}
At the coefficient prime $\ell$, choose independently a common sign for all residual roots of each order $l^a>N$. Set every other sign equal to one. These choices give elements of $R$ by the idempotent construction of \cref{sec:sharp}. The prescription is trivial on the prefix since its residual orders are at most $N$. It is also trivial at every root of $p$-power order, including all thickenings. The order $l^a$ survives reduction at $\ell$. Every factor around that orbit sees the chosen sign, so its return trace is multiplied by that sign since $h_{l^a}$ is odd. By \cref{prop:persist} the trace is nonzero. Any two distinct lists therefore differ by a conjugacy invariant. A negative sign prevents diagonality because the unchanged coefficient-$p$ factor fixes the only possible global trace. The all-positive list is the original form.
\end{proof}

For $p=5$ and $l=31$ we have $5^3-1=4\cdot31$. If $\tr V=-2$ and $\det V=5$ then
\[
       h_{31^a}=3\cdot31^{a-1},\qquad
       \tau_a\equiv 22\pmod{1-z_{31^a}}\qquad(a\ge1).
\]
Thus one may take, for example, $\ell=3$ over $\Z[1/74]$ or $\ell=11$ over $\Z[1/42]$. This argument uses a trace over a finite residue field to prove nonvanishing in characteristic zero. It imposes no condition on the vanishing of traces at orders outside the chosen tower.

\subsection{Two independent choices with fixed Taylor expansions}\label{sec:joint}

We can arrange both phenomena for one reference without changing its entire expansion on the five-power tower. The separation by parity below uses that two is inverted. The earlier theorem over $\Z$ does not require this splitting.

\begin{thm}\label{thm:joint}
Let $p=5$, $2\in S$, $31\notin S$, and let $C_*\in M_2(H)$ have determinant $d$ and $\tr(C_*(1))=-2$. Given $N_0\ge5$, there is $C_0\in M_2(H)$ of the same determinant and first image as $C_*$, and a family of normalized sign twists $C_{I,K}$ of $C_0$ over $R$, indexed by pairs of subsets of the positive integers. They satisfy the following properties.
\begin{enumerate}
\item All $C_{I,K}$ agree with $C_*$ modulo $P_{N_0}$ and on every jet at every root of $5$-power order, including unity. They agree with one another on the full coefficient-$5$ factor. Their determinant maps, images and conjugation actions agree with one another at every iterate, on the respective domains above.
\item Two members are isomorphic if and only if both indices coincide. Their periodic characteristic polynomials, including repetitions, agree if and only if their $K$ indices coincide.
\item A member descends if and only if $K$ is empty.
\end{enumerate}
\end{thm}
\begin{proof}
Fix a retained prime $L$ outside $\{5,31\}$. In the construction of \cref{thm:many} start with $N\ge\max(N_0,L,31)$ also larger than the inverted primes. Keep $h,m,\ell$ as there, but use orders $2m$ and $2m\ell$. For odd $m$ the map $q\mapsto -q$ identifies these two branches, including their overlap, with the original pair. The substitution commutes with this map. The periods are unchanged, the prime-to-$l$ parts still exceed $N$ for every prime $l$, and $2m\mid\ell-1$.

Prescribe $F(q)U(-q)JF(q^5)^{-1}$ on the new pair, with the notation of \eqref{eq:special}. We keep $F(q)$, since its determinant quotient is $d(q)$. The factors $q-1,q^5-1$ are units on both branches by the order test. The two returns in $F$-coordinates at $-z,-zw$ are exactly those already calculated at $z,zw$. Lift the right multiplier with prefix fixed as in \cref{thm:many}. We may force this lift to be the identity at every odd order to all multiplicities. Indeed the products of even and odd cyclotomic factors of any $P_n$ are comaximal over $B$. In each retained residue characteristic, reduction removes only a power of an odd prime from an order, preserving parity. The resulting Chinese remainder decompositions are compatible as $n$ increases. Keep the even component of the lift and take identity on the odd component. Increase $N$ to $2m\ell$ and continue. The limit $C_0$ has the asserted first image and agrees with $C_*$ to all multiplicities at odd orders.

Use $I$ to select the sign changes at the successive coefficient primes $\ell$ on the chosen residual roots of order $2m$. As before the only affected orders there are $2m\ell^j$, $j\ge0$. At $j=0$ the trace vanishes, and at $j>0$ the relative period is even. These changes preserve all periodic spectra. At each stage the first return forces anticommutation with $J$ and the second forces commutation for an intertwiner between opposite choices, giving the same contradiction upon reduction. These tests are unaffected by any change at $L$.

Independently, at coefficient $L$ use $K$ to select negative signs at all residual roots of the corresponding orders in the increasing list $31^a>N_0$. By \cref{cor:oneprime} distinct choices of $K$ give different traces at an order where they differ and a negative sign precludes descent for nonempty $K$, since the coefficient-$5$ trace is unchanged. For empty $K$ descent follows from \cref{thm:sign}. All signs preserve the stated prefix and the five-power jets. Their centrality gives the remaining equalities.
\end{proof}

In particular each list of periodic spectra in this family occurs in $2^{\aleph_0}$ isomorphism classes. Only the list with $K=\varnothing$ occurs in descending classes. The comparison with the initial $C_*$ concerns the first image. Equality of all iterated images holds within the constructed family.

\section{The rank of a norm obstruction}
In this section $\det C=d$, so the adjugate allows us to take $c=1$. The singular test is the first condition of \cref{thm:main} with $g=(q^p-1)^2$. We say that the periodic spectra are \emph{diagonal and simple} if for every $m>1$ prime to $p$ all the return polynomials come from one polynomial in $B[z_m][X]$ separable over $K_m$. The discriminant may vanish in some residue fields.

By \cref{thm:main,cor:regular}, once such a matrix passes the singular test it descends exactly when each of these polynomials occurs as the characteristic polynomial of $\Nm_m(Y_m)$ for some $Y_m\in\GL_r(K_m)$. Thus two matrices under these hypotheses with the same periodic polynomials have the same verdict on existence of a form. The repeated-root example in \S5.2 shows the role of simplicity.

\begin{thm}[Minimum ranks]\label{ranks}
Consider $C\in M_r(R)$ with $\det C=d$, passing the singular test and having diagonal simple periodic spectra. If $C$ fails to descend then $r\ge2$. If in addition $C=u C_0$ for a scalar $u\in R$ and $C_0\in M_r(H)$ of determinant $d$, then failure of descent implies $r\ge8$.

Both bounds apply to every admissible $p,S$. Both are attained for $p=29$ and $S=\{2,5\}$, so give the respective minima as $p,S$ vary.
\end{thm}
\smallskip\noindent The proof first constructs examples. It then rules out smaller scalar twists. A scalar keeping the determinant satisfies $u^r=1$, since $d$ is regular by monic cancellation on the cofinal tower $(dP_n)$.

\subsection{The order-twenty component}
We begin by constructing a torsion unit that will enter the two examples in different ways. Let $p=29$ and $S=\{2,5\}$. The $\{2,5\}$-part of $m$ is $2^{v_2(m)}5^{v_5(m)}$. When it is $20$, write $y$ for the product of the $2$- and $5$-primary components of $z_m$, of order $20$. Thus $y=z_m^a$ with $a\equiv1\bmod20$ and $a\equiv0\bmod(m/20)$. Let $i_y=y^5$.

\begin{lem}\label{unit}
There is $u\in R^\times$, $u^8=1$, equal to one on all jets outside the component with $\{2,5\}$-part $20$, with scalar returns
\[
 \varepsilon_m=
 \begin{cases}
 i_y^{\,h_m/2}&\text{on that component},\\
 1&\text{elsewhere}.
 \end{cases}
\]
\end{lem}
\begin{proof}
Fix a retained $\ell$. Each finite level splits into complete local factors indexed by Frobenius orbits of residual roots of unity. Indeed modulo $\ell$ this is the primary decomposition of $P_n$, and the idempotents lift uniquely in the finite free $\Z_\ell$-algebra. A residual root of order $b$ prime to $\ell$ lifts uniquely in its factor to a root of $T^b-1$ with that residue. This follows by simple-root lifting, first over the nilpotent radical modulo $\ell$ and then modulo increasing powers of $\ell$. The corresponding constants are the unramified integers of residue degree $\ord_b(\ell)$ (degree one for $b=1$), as follows by lifting the irreducible factor of $T^b-1$. These lifts are compatible across levels. One may therefore assign constants to geometric residual roots equivariantly under $\ell$-power Frobenius. The action of $\psi$ on such assignments is precomposition by the $29$th power.

On the specified component $20\mid m$, so $h_m$ is even since $\ord_{20}(29)=2$. On primitive twentieth roots the $29$th power has order two and fixes $i_y$. On a pair of distinct residual labels exchanged by this power assign $i_y$ on one and $1$ on the other, equivariantly. On a fixed label put $f=\ord_{20}(\ell)$. Its field automorphism $\sigma$ induced by $29$ has order two, so $f$ is even and $8\mid\ell^f-1$. On $\mu_8$ the automorphism has exponent $1$ or $5$ since it fixes $i_y$. Thus $b\mapsto b\sigma(b)$ maps $\mu_8$ onto $\mu_4$. Choose $b$ with product $i_y$. Pull the assignments back by the order-twenty projection on the specified component and use one elsewhere. Reduction at $\ell$ preserves that projection, including at orders divisible by $\ell$. Pairing the successive factors of the return gives the formula.
\end{proof}

\subsection{Two examples and the obstruction at five}
Use the same unit $u$ to define
\[
 C_2=\diag(2u,d/(2u)),\qquad
 C_8=u\,\diag(2^{-4},2^{-3},2^{-2},2^{-1},1,2,2^3,2^6d).
\]
Both determinants equal $d$. Both matrices agree with their respective untwisted references on all thickenings at $29$-power orders, so pass the singular test. For $m>1$ prime to $29$,
\[
 \prod_{j=0}^{h_m-1}d(z_m^{29^j})=
 \prod_{j=0}^{h_m-1}\frac{z_m^{29^{j+1}}-1}{z_m^{29^j}-1}=1 .
\]
The two return eigenvalues for $C_2$ are
$2^{h_m}\varepsilon_m$ and $2^{-h_m}\varepsilon_m^{-1}$.
For $C_8$ they are $2^{jh_m}\varepsilon_m$ for the eight indicated exponents. These expressions belong to $B[z_m]$, with pairwise distinct absolute values within each list. The spectra are simple also under every repetition. In rank two the two summands of the trace have different moduli. In rank eight they are positive real numbers times a common root of unity. Thus both traces are nonzero.

At $m=20$ the period is two. Write $K=\Q(y)$, $i=i_y$ and $\sigma(y)=y^{29}$. By specializing a form to $K$ and choosing a basis, we would obtain a $\sigma$-semilinear map $F$ over $K$ whose square has simple eigenvalue $4i$ for $C_2$ and $i$ for $C_8$. The characteristic polynomial of $F^2$ is determined by the prescribed returns, by necessity in \cref{thm:main}. The eigenline is $F$-stable since $F$ commutes with its square and the eigenvalue is fixed by $\sigma$. Writing $F$ on that line as $b\sigma$ and dividing $b$ by two in the first case would give
\[
                         b'\sigma(b')=i .
\]
At a prime above five, the fourth roots lie in $\Q_5$ and the extension generated by a primitive fifth root of unity is totally ramified of degree four, by the translated Eisenstein polynomial. The automorphism fixes the fourth roots and inverts the fifth roots. It preserves the place and acts trivially on the residue field. Thus $b'$ is a unit and $i$ must be a square modulo five. Neither $2$ nor $3$ is a square in $\F_5$. This proves failure of descent for both matrices.

In rank one the determinant prescribes the matrix $d$ itself, which descends. For $C_2$ the two coordinates are twisted by inverse scalars. Relative to $\diag(2,d/2)$ the conjugation action on $E_{12}$ changes by $u^2$, which cannot be one since the scalar return of $u$ at order twenty is $i$. The normalized sign criterion in rank two is therefore consistent with this example.

\subsection{Lower bound for scalar twists}
\begin{prop}\label{scalar}
Let $8\nmid r$ and assume that the odd part of $r$ is squarefree. Suppose $C=uC_0$ with $C_0\in M_r(H)$, $\det C_0=d$, and $u^r=1$ in $R$. If $C$ passes the singular test and has diagonal simple periodic spectra, then $C$ descends.
\end{prop}
\begin{proof}
Fix one periodic $m$, abbreviate $K=K_m$, $\sigma=\sigma_m$, $h=h_m$. For each prime power $\lambda^b\parallel r$ put $\lambda^b$ into $e$ if that power does not divide $m$ and into $f$ otherwise, with empty products equal to one. Thus $r=ef$. Then $f\mid m$, $(e,f)=1$, and $(e,m)\le2$. The Chinese remainder theorem and Dirichlet's theorem \cite{Dir} give a retained prime $\ell\nmid 2mr$ with
\[
                 \ell\equiv p\pmod m,\qquad
                 \ell\equiv-1\pmod e .
\]
The only possible common prime of $e$ and $m$ is two, when $4\parallel r$ and $2\parallel m$. In that case $p$ is odd. The residues therefore agree modulo $(e,m)$ and each is a unit for its modulus. Dirichlet applies to the combined invertible residue class modulo $\operatorname{lcm}(m,e)$, allowing us to discard $S$ and the prime divisors of $2mr$. This prime may depend on $m$.

Choose a place $v$ of $K$ over $\ell$. The extension $K_v/\Q_\ell$ is unramified of degree $h$ and $\sigma$ acts there as arithmetic Frobenius. Indeed the orbit of a primitive $m$th root under the $\ell$th power has length $h$, and it lifts uniquely. Let $x$ be the value of $u_\ell(z_m)$ in this factor and write $x=x_e x_f$ in its relatively prime torsion parts. The $f$-part comes from $\mu_f(K)$. Frobenius inverts $x_e$ since its order divides $e$ and is prime to $\ell$. The product of its $h$ conjugates is one for even $h$. For odd $h$ we have $x_e=x_e^{-1}$ because $\sigma^h=1$ and $\sigma$ acts by inversion on this part, and the product is the norm of the global sign $x_e$.

It follows that the scalar return at $v$ is the image of $\Nm_m(\beta)$ for some $\beta\in\mu_r(K)$. Take $Y=\beta C_0(z_m)$. The characteristic polynomial of $\Nm_m(Y)$ and the given diagonal polynomial agree under the single embedding $K\hookrightarrow K_v$. They agree over $K$ and in all other factors. This proves the rational norm test by separability. Now \cref{cor:regular,thm:main} give descent, with the finite exceptional sets allowed to depend on $m$.
\end{proof}
All $r<8$ satisfy the proposition. This completes the proof of Theorem~\ref{ranks}. The two examples give the minima even if nonvanishing of every return trace is also required.

\section{The underlying projective module}
\begin{thm}\label{split}
For every finite projective $H$-module $P$ of constant rank $r\ge1$ there is an isomorphism
\[
                       P\simeq H^{r-1}\oplus\det P .
\]
In particular a given form has free underlying module if and only if its determinant line is trivial.
\end{thm}

\begin{proof}
It suffices for $r\ge2$ to split a copy of $H$ from $P$ and then apply induction to the complement. Refine the sequence of products $P_n$ by adjoining one cyclotomic factor at a time, beginning with $q-1$. The refined sequence has the same limit. We construct compatible unimodular sections and retractions of the reductions of $P$. The initial reduction is free over the principal ideal domain $B$.

Write $a$ for the current product and $b=\Phi_j$ for the new factor. If $b\mid a$, reduction from $B[q]/(ab)$ to $B[q]/a$ has square-zero kernel. Every lift of a unimodular column remains unimodular, by the residue-field test. For a fresh factor put $A=B[q]/b=B[\zeta_j]$, let $\alpha$ be the nonzero image of $a$ in $A$, and $Q=P\otimes_H A$. The new ring is
\[
                (B[q]/a)\times_{A/\alpha A} A .
\]
This follows from $(a)\cap(b)=(ab)$, checked by cancellation in the domain $A$. The same gluing description for $P$ follows by applying its idempotent on a finite free module.

We claim that any prescribed unimodular section on $A/\alpha A$ lifts to one over $A$. Choose a lift $x\in Q$ that is nonzero generically, adding an element of $\alpha Q$ if needed. If the overlap is zero start with any generically nonzero $x$. Its zeros in the closed fibres form a finite set disjoint from the support of $A/\alpha A$. Indeed a functional nonzero on $x$ exists over $A$ by finite projectivity and any nonzero ideal in $A$ has finite quotient. Choose $y\in\alpha Q$ nonzero at these zeros by the Chinese remainder theorem. We can make $x,y$ generically independent by adding to $y$ an element of $Q$ multiplied by a nonzero element of $\alpha A$ times the product of those maximal ideals. Here $r\ge2$ is used.

The fibres where $x,y$ are dependent form a finite set by applying the same argument to $x\wedge y$. They never vanish simultaneously. At each exceptional fibre at most one residue of $t$ makes $x+ty$ zero. Choose $t\in A$ avoiding all forbidden residues by the Chinese remainder theorem. If $y$ vanishes there, $x$ is already nonzero and there is no forbidden residue. The argument works also over a residue field of order two. The section $x+ty$ is unimodular and has the prescribed reduction.

Glue this section with the old one. The result $v$ is unimodular since every prime of the glued ring contains one of the factors. To extend the old retraction take any lift $f$ in the dual and any functional $g$ with $g(v)=1$. Then
\[
                          f+(1-f(v))g
\]
is a retraction compatible with the previous one. The inverse limits of sections and retractions lie in $P$ and $P^\vee$, respectively, since both are summands of finite free modules. Their composition on $H$ is the identity. The rank-one remainder after iteration is identified by the top exterior power.
\end{proof}

\begin{prop}\label{fixed}
Suppose $\det C=d^e$ with $e\in\Z_{\ge0}$. Every form $(L,D,A)$ satisfies
\[
                       \psi^*\det L\simeq\det L .
\]
If all reductions $L_n=L\otimes_H H_n$ are free, its determinant obstruction belongs to the $\psi^*$-fixed subgroup of
\[
                 \ker(\Pic H\longrightarrow\varprojlim_n\Pic H_n)
                   \simeq\varprojlim\nolimits^1_n H_n^\times .
\]
\end{prop}
\begin{proof}
Let $W=\operatorname{Hom}(\psi^*\det L,\det L)$. In the frame over $R$ given by $A$, the section $\det D$ becomes $d^e$. For $e>0$ the injection $H/d^e\to R/d^e$ follows from the finite polynomial quotient and coefficient injection. In fact for each finite cyclotomic product $a$, the tower $(aP_n)$ is cofinal with $(P_n)$ and monic cancellation gives the quotient formula and regularity of $a$. Applying the injection to the projective summand $W/d^eW$ shows that $\det D=d^e w$ in $W$. For $e=0$ take $w=\det D$. The map $w$ becomes invertible over $R$ by cancellation. It is an isomorphism modulo each $P_n$, since testing at every retained coefficient prime detects an isomorphism of finite modules over $H_n$. This detection follows by faithful flatness after localization at each maximal ideal. The inverses are compatible and pass to the limit on finite projective summands.

For the last identification write $\rho_n:H_{n+1}\to H_n$ for reduction. Chosen generators $b_n$ of the finite determinant lines differ by
$\rho_n(b_{n+1})=c_n b_n$, with $c_n\in H_n^\times$, using the given identifications. Their discrepancies define a class in
\[
 \prod H_n^\times\ \big/\ \big\{(a_n/\rho_n(a_{n+1}))_n:\ a_n\in H_n^\times\big\}.
\]
It vanishes exactly when the generators can be made compatible. Conversely every such list defines a tower of free lines with transition isomorphisms, effective by \cref{lem:eff}. Replacing $b_n$ by $a_nb_n$ changes the ratio by $\rho_n(a_{n+1})/a_n$, so the quotient identifies exactly the isomorphism classes. Tensor product multiplies ratios, and substitution acts termwise since $\psi$ preserves all $(P_n)$.
\end{proof}

Here $H_n$ has uncompleted coefficients. If it is replaced by $H_n\otimes_B\widehat B$ with $\widehat B=\prod_{\ell\notin S}\Z_\ell$, the unit transition maps are surjective. In each coefficient factor the rings are semilocal, and the lift can be adjusted to be a unit at the finitely many maximal ideals outside the quotient by the Chinese remainder theorem. Take the product of the lifts. The resulting derived limit vanishes by recursive choice. Thus the two unit towers must be distinguished. For the uncompleted tower, the group on the right of \cref{fixed} is an obstruction group only after the finite classes have been trivialized. Theorem~\ref{split} tests an individual module. Existence of a free form for a given $C$ requires a trivial determinant for at least one choice of form.

\section{An obstruction to a second power substitution}
We now fix $p=5$ and use the \emph{entire} coefficient factor
\[
             \Rf=\varprojlim_n (H_n\otimes_B\Z_5) .
\]
In particular $\Rf$ differs both from the finite quotient $R_5=H_5\otimes_B\bh$ and from the Taylor chart $\Z_5[[q-1]]$ at unity. A finite-level projection allows evaluation of an element of $\Rf$ at every root of unity in $\overline{\Q}_5$.

At an unbounded sequence of stages take distinct odd primes $r,s>N$ with $N\to\infty$ and put
\[
 h=rs,\qquad m=(5^h-1)/4,\qquad
 \ord_\ell(5)=4m,\qquad h'=\operatorname{lcm}(h,4m)
\]
for a prime $\ell$ as in the proof of \cref{thm:many}. In particular $m$ is odd, $\ord_m(5)=h$, $\ell\equiv1\bmod 4m$, and $4\mid h'$. Fix one choice of $\epsilon\in\{1,-1\}$ throughout the sequence. For $\epsilon=-1$ assume $2\in S$. At each stage set
\[
           n=m\ell\quad(\epsilon=1),\qquad n=2m\ell\quad(\epsilon=-1).
\]
Our prescription is the following identity in $M_2(\Z_5[q]/\Phi_n(q))$,
\begin{equation}\label{eq:branch}
 \begin{gathered}
 C\bmod\Phi_n = F(q) U(\epsilon q) J F(q^5)^{-1},
 \qquad F(q)=\diag((q-1)^{-1},1),\\
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
 \qquad U(x)=\Phi_\ell(xJ)\Phi_\ell(-xJ)^{-1}.
 \end{gathered}
\end{equation}
All inverses exist by the unit checks in \cref{thm:many,thm:joint}. Equivalently, the formula must hold at $Q=\epsilon zw$ for \emph{every} pair of primitive roots $z,w\in\overline{\Q}_5$ of orders $m,\ell$. Indeed the quotient is torsion-free and $\Phi_n$ has distinct roots in characteristic zero. A single orbit under the fifth power need not contain $Q^t$.

\begin{thm}[Obstruction to a second arrow]\label{other}
Let $C\in M_2(\Rf)$ satisfy \eqref{eq:branch} along such a sequence. For every retained prime $t\ne5$ there is no $D\in M_2(\Rf)$ invertible over $\Rf[1/\Phi_t(q)]$ satisfying
\begin{equation}\label{eq:two}
                    C\psi_5(D)=D\psi_t(C).
\end{equation}
In particular none of the arrows in the specific families constructed in the proofs of \cref{thm:many,thm:joint} admits such a commuting second arrow over $R$.
\end{thm}

In those proofs each prescription is made on the whole cyclotomic quotient. All later stages preserve it, and all sign changes leave the coefficient-five factor unchanged. Projection from $R$ to this factor respects both substitutions. This gives the last assertion from the first, irrespective of descent of any chosen twist.

\subsection{The trace condition and a cyclotomic norm}
Fix $t$ and a late stage. For every prime $v\mid m$, we have $v$ odd and $\ord_v(5)\mid rs$. This order cannot be one since $v\nmid4$, so $v>N$. Thus $t$ is prime to $m\ell$ for $N>t$. In the case $\epsilon=-1$ it is also odd. Both $Q=\epsilon zw$ and $Q^t$ have period $h'$ under the fifth power. Since $Q$ has order different from $t$, $D(Q)$ is invertible. Iteration of \eqref{eq:two} gives
$C^{[h']}\psi_5^{h'}(D)=D\psi_t(C^{[h']})$. At $Q$ this becomes
\[
                  C^{[h']}(Q) D(Q)=D(Q) C^{[h']}(Q^t).
\]
By \eqref{eq:branch} at both arguments, the two traces come from the prescribed rational matrices over the same cyclotomic field. Their equality in an embedding into $\overline{\Q}_5$ therefore holds in every complex embedding. This argument uses no complex evaluation of the entries of $D$.

In \eqref{eq:branch} the $F$ factors telescope. The length-$h'$ return has determinant one, since $J$ and $U$ do. On the $i$-eigenspace of $J$ after conjugation, the corresponding return eigenvalue is
\[
 A(z,w)=i^{h'}\prod_{j=0}^{h'-1}
        \frac{1-i x_j}{1+i x_j}
        \frac{1+i x_j w^{5^j}}{1-i x_j w^{5^j}},
 \qquad x_j=z^{5^j}.
\]
Indeed $\Phi_\ell(X)=(1-X^\ell)/(1-X)$, and $\ell\equiv1\bmod4m$. The other eigenvalue is $A(z,w)^{-1}$. Writing $A'=A(z^t,w^t)$ with the same choice of $i$, trace equality gives $(A'-A)(A'-A^{-1})=0$. This uses the two eigenvalues of each return, even if they coincide.

Take the relative norm from $\Q(i,z,w)$ to $\Q(i,z)$. It runs over all $\ell-1$ primitive choices for $w$ since $\ell\nmid4m$. Each second fraction contributes one, by $\Phi_\ell(\pm i x_j)=1$. The same calculation works after replacing $(z,w)$ by $(z^t,w^t)$, because $t$ is prime to $m\ell$. The first fractions repeat $h'/h$ times. For
\[
 g(x)=\log\left|\frac{1-i e^{2\pi i x}}{1+i e^{2\pi i x}}\right|,
 \qquad S_h(a)=\sum_{j=0}^{h-1}g(a5^j/m),
\]
we obtain $\log|\Nm(A)|=(\ell-1)(h'/h) S_h(a)$ at $z=e^{2\pi i a/m}$. Thus \eqref{eq:two} requires
\begin{equation}
                        |S_h(a)|=|S_h(ta)|\quad ((a,m)=1).            \label{eq:sums}
\end{equation}

\subsection{Two successive limits}
For fixed $t$ and any fixed positive integer $a$, the coprimalities in \eqref{eq:sums} hold once $N>\max(t,a)$. Reversing the order of summation gives
\[
 S_h(a)=\sum_{j=1}^h g\left(\frac{4a}{5^j(1-5^{-h})}\right)
   \longrightarrow \mathcal S(4a),\qquad
 \mathcal S(x)=\sum_{j\ge1} g(x/5^j)\quad(x\in\Z).
\]
The original arguments have odd denominators, as do the arguments of the limit series for integral $x$. None can be an odd quarter modulo one. The argument in the finite sum is bounded by $5a/5^j$, uniformly for $h\ge j$. Since $g(0)=0$ and $g$ is differentiable near zero, the tail is uniformly bounded in absolute sum by a geometric tail for each fixed $a$. Consequently
\begin{equation}\label{eq:limit}
                   |\mathcal S(4a)|=|\mathcal S(4ta)|
                       \quad\text{for every integer } a\ge1 .
\end{equation}

Only now choose $a=(5^k-1)/16$ with $k$ a positive multiple of four. For $1\le j\le k$ the argument $4a/5^j$ is congruent to $1/4-1/(4\cdot5^j)$ modulo one. For each fixed odd $v\in\{1,t\}$, put $\chi(v)=1$ if $v\equiv1\bmod4$ and $-1$ otherwise. We have
\[
 g\left(\frac v4-\frac{v}{4\cdot5^j}\right)
 =\chi(v)\big(j\log5+\log(4/\pi)-\log v\big)+O_v(5^{-2j})
\]
as $j$ grows. Indeed $g(1/4-\delta)=\log|\cot(\pi\delta)|$ and shifting by $1/2$ reverses the sign. Any initial exceptions contribute $O_v(1)$. For $j=k+b$ with $b\ge1$ the argument is $v(1-5^{-k})/(4\cdot5^b)$. No limiting value is an odd quarter modulo one since $v$ is prime to five. The whole tail is $O_v(1)$ by separating a fixed finite head from the geometric bound near zero. Therefore
\[
 |\mathcal S(4va)|=
 \frac{k(k+1)}2\log5 + k\log(4/\pi)-k\log v+O_v(1).
\]
The positive quadratic term justifies removing the sign $\chi(v)$ under the absolute value. For odd $t$ the two sides of \eqref{eq:limit} differ by $k\log t+O_t(1)$, a contradiction. For $t=2$, allowed only in the first construction, the leading arguments after doubling approach $1/2$, where $g$ vanishes with bounded derivative. Modulo one the first $k$ arguments belong to $[2/5,1/2]$ and their distances to $1/2$ sum to a bounded geometric series. The tail has arguments in $[0,1/10]$ approaching zero geometrically and is bounded as well. This also contradicts \eqref{eq:limit}, proving Theorem~\ref{other}.\hfill$\square$

\subsection{Consequences for the marked tower}
The obstruction belongs to the high-order prescriptions \eqref{eq:branch}. For example the diagonal family $C_p=\diag(\Phi_p(q),1)$ commutes for all distinct primes in the sense of \eqref{eq:two} by
\[
 \Phi_p(q)\Phi_t(q^p)=\frac{q^{pt}-1}{q-1}
                     =\Phi_t(q)\Phi_p(q^t).
\]
A change of frame preserves the obstruction. For an invertible $X$, the new arrows are $X^{-1}C\psi_5(X)$ and $X^{-1}D\psi_t(X)$. The two substitutions commute, so this transformation is reversible and preserves \eqref{eq:two}.

\begin{cor}\label{marked}
Suppose $2\in S$, $5,31\notin S$. For every $N\ge5$ there exist two global matrices $C^+,C^-\in M_2(H)$ of determinant $\Phi_5$ such that
\[
 C^+=\diag(\Phi_5,1),\quad C^-\equiv C^+\pmod {P_N},\quad
 (C^-)^{[j]}H^2=(C^+)^{[j]}H^2\quad(j\ge1).
\]
The two matrices agree modulo $\Phi_b^a$ for all odd $b\ge1$ and all $a\ge1$. The first extends to the diagonal commuting system at all retained primes. The second admits no arrow as in Theorem~\ref{other} for any other retained prime, even after coefficient completion.
\end{cor}
\begin{proof}
Take $C^+=\diag(\Phi_5,1)$. Split $H$ into its odd and even parts as in \S5.2. Each $\Phi_{5^j}$ is a unit on the even part. Indeed no maximal ideal of a finite even-order quotient contains that factor, since the residual orders would have opposite parities. The inverses on the finite quotients are unique and hence compatible.

To apply the precise statement of \cref{thm:joint} start there with an auxiliary $C_*$ equal to $C^+$ on the even part and to
\[
             \begin{pmatrix} -1&1\\1-\Phi_5&-1\end{pmatrix}
\]
on the odd part. Thus $\det C_*=\Phi_5$ and $\tr(C_*(1))=-2$. Take the global reference $C_0$ constructed in that proof for the prefix $P_N$. Define $C^-$ to be $C^+$ on the odd part and $C_0$ on the even part. The prefix agrees by construction. The fifth power preserves parity, so all products are equal on the odd part and invertible on the even part. This gives equality of the image modules inside the same $H^2$. The even part retains the infinitely many prescribed branches \eqref{eq:branch} with $\epsilon=-1$. Theorem~\ref{other} therefore applies.
\end{proof}
In particular the marked data in this corollary do not determine extendability. No equality of the two periodic spectra at even orders is asserted. Taking $S=\{2,37\}$ or $S=\{2,3,7\}$ is allowed. In the Taylor chart at unity both matrices coincide, so the diagonal commuting system works there for both.

\end{document}